\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=26mm,top=25mm,bottom=25mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\definecolor{ink}{HTML}{153347}
\definecolor{link}{HTML}{11625F}
\usepackage[colorlinks=true,urlcolor=link,linkcolor=link,citecolor=link,
  pdftitle={Divisibility and detection on homotopy groups for connecting maps of compact Lie groups},
  pdfauthor={Nuutti Kuosa},pdfsubject={Algebraic topology}]{hyperref}
\theoremstyle{definition}
\newtheorem{mainresult}{Theorem}
\newtheorem{maincor}[mainresult]{Corollary}

\title{\bfseries\Large\color{ink}Divisibility and detection on homotopy groups for connecting maps of compact Lie groups}
\author{Nuutti Kuosa}
\date{}
\begin{document}
\maketitle
\vspace{-1em}
\begin{abstract}
For a map to the classifying space of a compact connected Lie group we ask two questions about its connecting map. Which homotopy groups of the fiber guarantee ordinary nullity for every such map with sections after prime completion? When does vanishing on homotopy groups already detect ordinary nullity? The first answer is a condition on divisible subgroups, together with a simultaneous realization theorem. For the second, we require sections and restrictions on divisible torsion only at primes at which the group fails to split locally as a product of odd spheres. For special orthogonal groups we find the least common set of primes and give examples separating the roles of the two requirements.
\end{abstract}

\section{Two nullity questions}

Let $G$ be a compact connected Lie group, $B=BG$ and $f:(E,x_0)\to(B,b_0)$ a based map of connected spaces of CW type. Write $F=\operatorname{hofib}(f)$ and $i:G\simeq\Omega B\to F$ for the connecting map. Throughout, $F$ is $c$-connected with $c\ge1$. Write $\mathrm{Sec}(S)$ for the following hypothesis on a set $S$ of primes.

For each $p\in S$, the map $f_p^\wedge$ obtained by mod-$p$ homology localization admits a homotopy section.

We call this localization completion at $p$. Use a functorial pointed localization model. The sections need no mutual compatibility. Detection uses based homotopy classes. The homotopy sections can be taken in well-pointed CW models, and they may be chosen based since the completed spaces are simply connected, as shown in \S{}2. No finite generation assumption is made on $F$ or $E$. Define
\[
D_c(G)=\{r>c:\pi_r(G)\otimes\mathbb Q\ne0\},
\qquad L_r=\pi_r(G)/\operatorname{Tor}\pi_r(G).
\]
For an abelian group $P$, let $\operatorname{Div}(P)$ be the sum of all its divisible subgroups. The sum is divisible by division in the finitely many summands of any given element. Call $P$ reduced when this subgroup is zero.

\begin{mainresult}[Uniform nullity]
Suppose $\mathrm{Sec}(\mathcal P)$ holds for the set $\mathcal P$ of all primes. Fix abelian groups $P_r$ in the distinct degrees $r\in D_c(G)$. Allow $f$ to vary subject to these assumptions and identifications $\theta_r:\pi_r F\cong P_r$. Apart from connectivity we prescribe no homotopy groups in other degrees. The induced maps there vanish by connectivity or because their source is torsion and the orbit factors through a rational space, as shown in \S{}2.

\begin{enumerate}\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}
\item For every such $f$, the homomorphisms $\theta_r i_*$ factor through $L_r$. The set of resulting tuples is exactly
\[
\prod_{r\in D_c(G)}
\operatorname{Hom}_{\mathbb Z}(L_r,\operatorname{Div}(P_r)).
\]
All tuples occur already with fiber of type $\prod_{r\in D_c(G)}K(P_r,r)$.
\item The statement that every member of this family has a null-homotopic connecting map is equivalent to reducedness of all the $P_r$.

\end{enumerate}
\end{mainresult}

The quantifier in part 2 matters. For any choice of the groups the product projection has null connecting map. Also, part 1 by itself would only imply vanishing on homotopy groups in the reduced case. The passage to ordinary nullity is the point of \S{}\S{}3--4. Write $P[p]$ for the kernel of multiplication by $p$ on an abelian group $P$.

\begin{mainresult}[Detection on homotopy groups]
Let $S(G)$ consist of primes $\ell$ for which $G_{(\ell)}$ is not homotopy equivalent as a space to a product of localized odd spheres of the rational degrees of $G$, including multiplicities and circles. This set is finite. Put $S=S(G)$. If $\mathrm{Sec}(S)$ holds and
\[
\operatorname{Div}(\pi_r F)[p]=0\qquad (r\in D_c(G),\ p\in S),
\]
then $i\simeq *$ if and only if $i_*$ vanishes on all homotopy groups. In fact it suffices to check vanishing on any chosen integral lifts of bases of the free quotients $L_r$ with $r\in D_c(G)$. No section is required outside $S$. Equivalently, the group hypothesis excludes nonzero homomorphisms from the Prüfer $p$-group to $\pi_rF$. A nonzero image is divisible with an element of order $p$, and conversely such an element in the divisible part has compatible successive $p$-th roots.

For $G=\mathrm{SO}(q)$, $q=2k+1$ or $2k+2$ with $k\ge2$ and $1\le c<4k-1$, the least common set for the two hypotheses, for each fixed $c$ in this range and uniformly over all permitted maps, is
\[
S_k=\{p\text{ prime}:p<2k\}.
\]
Each $p\in S_k$ is necessary in the torsion hypothesis even with sections at all primes. Each is also necessary in the section hypothesis even with reduced groups and all other sections present. This optimality is uniform over the allowed fibers and concerns one prime set across all the indicated degrees. The examples test the top degree alone. We do not assert that every prime on the list is needed separately in every lower degree.
\end{mainresult}

\begin{maincor}
In the special orthogonal case of Theorem B let $d=4k-1$ and let $e$ be the next smaller distinct rational degree of $G$. For $e\le c<d$ impose $\mathrm{Sec}(S_k)$ and prescribe only $\pi_dF\cong P$. The implication from vanishing on all homotopy groups to ordinary nullity holds for every such map exactly when $\operatorname{Div}(P)[p]=0$ for every prime $p<2k$. This allows divisible rational vector groups and divisible torsion away from those primes. The equivalence remains true with $\mathrm{Sec}(\mathcal P)$ in place of $\mathrm{Sec}(S_k)$.
\end{maincor}

For example, take $G=\mathrm{SO}(8)$ and $7\le c<11$. Theorem A concerns the entire divisible subgroup of $\pi_{11}F$. For the implication in Corollary C, only its elements of orders 2, 3 and 5 matter. This distinction also explains why ordinary nullity cannot in general be inferred from calculations on spheres.

\section{A lift with selected primes inverted}

Assume $\mathrm{Sec}(S)$, now allowing any set of primes. Put $R_S=\mathbb Z[1/p:p\in S]$ and $Z_S^\wedge=\prod_{p\in S} Z_p^\wedge$. For a fixed $S$ we also write $\widehat E$, $\widehat B$ and $\widehat f$ for the resulting spaces and map. Thus $R_{\mathcal P}=\mathbb Q$. Inverting the primes in $S$ should be distinguished from completing at them.

Work in compactly generated weak Hausdorff spaces, using their products and internal mapping spaces. Take a numerable universal principal right bundle $EG\to B$ with $e_0\in EG$ over $b_0$. Both $B$ and $E$ are simply connected. Define
\[
D=B\times^h_{\widehat B}\widehat E,\qquad
K=\operatorname{hofib}(\widehat E\to\widehat B).
\]
Use triples $(b,w,\ell)$ where $\ell$ is a path from $\widehat f(w)$ to the completion image of $b$. The completed sections give a strict section $s:B\to D$ by applying their product and its section homotopy to that image. Naturality of completion gives $k:E\to D$ strictly over $B$. Fix the corresponding homotopy in the square.

Use actual pullbacks
\[
F=E\times_B EG,\qquad U=D\times_B EG .
\]
They model the homotopy fibers over $B$ since $EG$ is contractible and the bundle is a fibration. Thus $U\simeq K$ and the equivariant map $\widetilde k:F\to U$ models the induced map of fibers. More precisely the map of spans using $\{e_0\}\to EG$ induces a weak equivalence on homotopy pullbacks, natural for $k$. The resulting action of $G$ on $F$ has orbit the connecting map with our convention for $G\simeq\Omega B$. Indeed a loop in $B$ lifts from $e_0$ in $EG$ and ends at $e_0g$. In the pullback model for the homotopy fiber, keep the point of $E$ fixed over the basepoint and take this endpoint in $EG$. This is precisely the orbit. Equivalently, invert the usual comparison to the path model by lifting paths backwards from $e_0$. A change to inverse loops only precomposes with inversion.

{\bfseries\color{ink} A fact about homotopy fibers.} If $X$ and $Y$ are simply connected, then the homotopy fiber $J$ of any map $X\to Y$ is connected and simple. Indeed $\pi_1(\Omega Y)\to\pi_1 J$ is onto. In the model with Moore paths ending at the basepoint, appending a based loop of Moore loops gives a homotopy of the identity on $J$ back to itself. Its basepoint track represents the corresponding element of $\pi_1J$. Thus the action of that element on every homotopy group is trivial by change of basepoint, including conjugation on $\pi_1J$.

{\bfseries\color{ink} Locality of the lift.} For $Z=E,B$, the completion exact sequence of \href{https://webhomes.maths.ed.ac.uk/~v1ranick/papers/mayponto.pdf\#page=175}{May--Ponto, Theorem 11.1.2} gives $\pi_1(Z_q^\wedge)=0$, since $\pi_1 Z=0$ and $Z$ is connected. Homotopy groups commute with products, so $Z_S^\wedge$ is simply connected.

For $p\in S$ and $q\ne p$, a degree-$p$ map of $S^j$, $j\ge2$, is a mod-$q$ homology equivalence. The defining locality of $Z_q^\wedge$ implies that it acts bijectively on $\pi_j(Z_q^\wedge)$. Thus all positive homotopy groups of $\prod_{q\in S\setminus\{p\}} Z_q^\wedge$ are uniquely $p$-divisible, also when the product is infinite. Its pointed CW approximation is simply connected. By \href{https://webhomes.maths.ed.ac.uk/~v1ranick/papers/mayponto.pdf\#page=99}{May--Ponto, Theorem 6.1.1}, its reduced integral homology is uniquely $p$-divisible as well. The coefficient sequence now gives mod-$p$ acyclicity. Singular chains see the ordinary binary product, since maps from compact Hausdorff simplices into it are also continuous for the compactly generated product. The Künneth theorem over $\mathbb F_p$ for the two factors shows that $Z_S^\wedge\to Z_p^\wedge$ is a mod-$p$ homology equivalence. Since $Z\to Z_p^\wedge$ is one, so is $Z\to Z_S^\wedge$. This argument uses no finiteness of $S$ or of the homotopy groups. If $S$ is empty use the one-point product. The homotopy section of $\widehat f$ makes it onto on $\pi_2$, so $K$ is simply connected.

We claim $D_Z=\operatorname{hofib}(Z\to Z_S^\wedge)$ is $R_S$-local. For $p\in S$, the fiber is mod-$p$ acyclic. To see this, consider the homology Serre spectral sequence over the simply connected base $Z_S^\wedge$ with coefficients in $\mathbb F_p$. The edge isomorphism forces the entire bottom row to survive, and all other associated graded groups to vanish at infinity. If $t>0$ were the first nonzero degree in reduced fiber homology, $(0,t)$ could receive a nonzero differential only from the bottom row. It has no outgoing differential and hence would survive, a contradiction.
By the coefficient exact sequence multiplication by $p$ is bijective on all positive integral homology groups of $D_Z$, for every $p\in S$. As $D_Z$ is simple, \href{https://webhomes.maths.ed.ac.uk/~v1ranick/papers/mayponto.pdf\#page=99}{May--Ponto, Theorem 6.1.1} applied to a pointed CW approximation shows that its positive homotopy groups are $R_S$-modules. This argument also treats all primes at once. In that case rationality also follows from the \href{https://webhomes.maths.ed.ac.uk/~v1ranick/papers/mayponto.pdf\#page=196}{arithmetic square, Theorem 13.1.4} or \href{https://nyjm.albany.edu/j/2024/30-20v.pdf\#page=2}{Ronan, Theorem 1.2}, with no finite generation assumption.

Now use the square with the specified naturality homotopy
\[
\begin{array}{ccc}
E &\longrightarrow &\widehat E\\
\downarrow f&&\downarrow\widehat f\\
B &\longrightarrow &\widehat B
\end{array}
\]
Computing its total homotopy fiber by vertical fibers first, then by horizontal fibers first, identifies
\[
\operatorname{hofib}(\widetilde k)\simeq\operatorname{hofib}(D_E\to D_B).
\]
The left side is simple because $F$ and $U$ are simply connected. Every positive homotopy group on the right is an extension of a kernel by a cokernel of maps of $R_S$-modules. This applies also to $\pi_1$, which is abelian by simplicity. Every abelian group map between such modules respects division by primes in $S$, and bijectivity of multiplication by each such prime passes to extensions. Hence the total fiber is $R_S$-local by the same criterion.

{\bfseries\color{ink} Strict actions.} To obtain a strictly fixed endpoint, let $T=\operatorname{Map}(EG,U)$ with right action
\[
(h\cdot g)(e)=h(eg^{-1})g .
\]
The map $t:e\mapsto(s([e]),e)$ is fixed and $\eta:F\to T$ sending $x$ to the constant map with value $\widetilde k(x)$ is equivariant. Evaluation at a chosen point of $EG$ is a nonequivariant homotopy equivalence. Take
\[
A=\operatorname{hofib}_t(\eta),\quad v:A\to F,\quad W=\Omega_t T,
\]
using Moore paths from $\eta(x)$ to $t$ and Moore loops. By evaluation and a choice of path between endpoints, $A$ has the underlying weak homotopy type just computed. It is simple and $R_S$-local even for $c=1$. The path model gives strict actions. If CW approximation is needed for the locality statements, use it on underlying spaces when calculating maps out of CW complexes. The actions are used on the original models. In particular for based CW domains, weak equivalences of target spaces induce bijections on based homotopy classes, by the pointed Serre model structure.

Choose the point $x\in F$ over $e_0$ given by the basepoint of $E$ and a Moore path giving $y=(x,\beta)\in A$. Write $a(g)=yg$ and $\lambda(b)=y*b$ for loop concatenation. Then $va=i$ in the orbit model and $v\lambda$ is constant. The projection $v$ is a pullback of a path fibration. Concatenation with the reverse path gives a free homotopy inverse to the based map $W\to v^{-1}(x)$ induced by $\lambda$. The based map is therefore a weak equivalence and induces isomorphisms on the based homotopy groups. In particular
\[
\ker(v_*:\pi_j A\to\pi_j F)=\operatorname{im}\lambda_*,
\qquad (z*b)g=(zg)*(b\cdot g).
\]
{\bfseries\color{ink} Image on homotopy groups.} For $j\ge2$, the image of $v_*$ is a subgroup of $\pi_jF$ on which multiplication by every prime in $S$ is surjective, since the source is an $R_S$-module. If $S=\mathcal P$ this proves the upper inclusion in Theorem A, since $a_*$ then kills torsion.

In this all-prime case $\operatorname{im}v_*=\operatorname{Div}(\pi_j F)$ for $j\ge2$. The group $\pi_j U$ embeds in $\prod_p\pi_j(E_p^\wedge)$ by the completed sections. Each factor is reduced. Indeed, a member of a divisible subgroup would admit successive roots of orders $2,3,\ldots$ in that subgroup. Representative spheres and homotopies then give a map from the degree telescope of $S^j$ with that member on the initial stage. This simply connected telescope has vanishing reduced mod-$p$ homology by the homology direct limit. Its map to a mod-$p$ local space is null. Hence the member vanishes. Products and subgroups of reduced groups are reduced. The kernel of $\eta_*$ therefore contains the entire divisible subgroup, and exactness gives equality.

\section{One integer that works for every loop target}

For a compact connected Lie group, $H^*(BG;\mathbb Q)$ is a polynomial algebra on finitely many even generators, by \href{https://doi.org/10.2307/1969728}{Borel's calculation}. Represent them by maps to rational Eilenberg--Mac Lane spaces. Their product induces a rational cohomology isomorphism, hence a rational homotopy isomorphism. Consequently the rational homotopy degrees of $G$ are the generator degrees minus one, with multiplicities.

Choose based maps $\gamma_j:S^{r_j}\to G$ representing integral lifts of bases of the free quotients in these degrees, including degree one when present. Such quotients are finitely generated by finite generation for compact Lie groups (the universal cover is a vector group times a compact simply connected Lie group, and the fundamental group is finitely generated abelian). Multiplication gives
\[
m:M=\prod_{j=1}^b S^{r_j}\longrightarrow G,\qquad
m(u)=\gamma_1(u_1)\cdots\gamma_b(u_b).
\]
The odd spheres have one rational homotopy generator each, and the restrictions of $m$ to its factors represent the chosen bases. All spaces in this comparison are nilpotent since a connected Lie group is simple and the odd spheres are simple. The nilpotent rational Whitehead theorem gives a rational homology equivalence. The empty product causes no difficulty.

{\bfseries\color{ink} Local product lemma.} The primes dividing the order of $\bigoplus_j\widetilde H_j(C_m;\mathbb Z)$ for the mapping cone $C_m$ are exactly $S(G)$, independently of the basis lifts. The group is finite since $m$ is a rational equivalence of finite complexes. For any prime $\ell$ outside its support, $m$ induces a $\mathbb Z_{(\ell)}$-homology equivalence, hence an equivalence after localization by nilpotence.

Conversely, suppose $G_{(\ell)}$ splits as the indicated product as a space. Write $R=\mathbb Z_{(\ell)}$. Its cohomology over $R$ is exterior. Evaluation on spheres pairs the degree-$r$ indecomposables of this algebra perfectly with $L_r\otimes R$. Products of positive-degree classes evaluate to zero on spheres and torsion maps pair trivially over $R$. On a product of odd spheres the sphere inclusions generate the free quotient of the localized homotopy groups, paired with the cohomology generators. This also applies to degree one. The pairing is natural under space equivalences and localization. By restricting $m$ to its factors we see that $m^*$ induces an isomorphism on indecomposables, with the entire invertible matrix in each repeated degree. The filtration by powers of the positive-degree ideal gives an isomorphism of the exterior algebras. The localized homology groups are finite free over $R$, so $m$ is a homology equivalence there as well. This proves the assertion. No multiplicative property of a chosen splitting was used.

{\bfseries\color{ink} Suspension lemma.} There is $N>0$ with prime factors only in $S(G)$, depending on $m$ alone, such that $m^*:[G,\Omega Y]_*\to[M,\Omega Y]_*$ has image containing the $N$th power of every class in the target, for every based space $Y$.

{\bfseries\color{ink} Proof.} Let $s$ be the product of the primes in $S(G)$, with $s=1$ for the empty product. Then $m$ is a homology equivalence over $\mathbb Z[1/s]$. On $\Sigma M$ write $[s]$ for the suspension pinch to $s$ copies followed by folding. Choose a based cellular representative of $[s]$ and take the telescope of its iterates on finite CW stages. Its positive integral homology is that of $\Sigma M$ tensored with $\mathbb Z[1/s]$. The telescope is simply connected and therefore $\mathbb Z[1/s]$-local by \href{https://webhomes.maths.ed.ac.uk/~v1ranick/papers/mayponto.pdf\#page=99}{May--Ponto, Theorems 6.1.1--6.1.2}. The initial inclusion extends up to homotopy along $\Sigma m$ by locality. The map from $\Sigma G$ and the homotopy on $\Sigma M$ have bounded height by compactness. Retract a sufficiently long finite initial telescope onto its last stage. This gives
\[
\rho:\Sigma G\to\Sigma M,\qquad \rho\circ\Sigma m\simeq_* [N]
\]
where $N$ is $s^a$ for some $a\ge0$. The $a$-fold iterate of the chosen based representative is based homotopic to $[s^a]$ by subdivision of the suspension interval. Use the reduced telescope for the based homotopy. Precompose the adjoint of any given map $M\to\Omega Y$ with $\rho$ and apply adjunction again. Pinch corresponds to loop multiplication. For Moore loops, rescaling to the unit interval gives a based weak equivalence, with a free homotopy inverse sending unit-interval loops to Moore loops of length one. To compare products, deform each Moore loop to length one by rescaling its length continuously, and then rescale the concatenation to the unit interval. The resulting homotopy is based because both loops stay constant at the basepoint pair. Thus rescaling gives a group isomorphism on based homotopy classes out of a based CW complex. $\square$

\section{Descent of the orbit}

Assume $S\supseteq S(G)$ and $\mathrm{Sec}(S)$. The map $m$ is an $R_S$-homology equivalence. With $A$ as in \S{}2 let $\alpha_j=[a\gamma_j]\in\pi_{r_j} A$. Each $\alpha_j/N$ exists uniquely. We first prove the following sufficient condition for ordinary nullity. For all $j$, require
\[
v_*(\alpha_j/N)=0.
\]
Choose $b_j:S^{r_j}\to W$ based with $\lambda_*[b_j]=\alpha_j/N$ by exactness. This applies also to degree one since $\pi_1F=0$ and multiplication by $N$ is invertible on $\pi_1 A$. Powers in $W$ induce multiplication on sphere classes, so $a\gamma_j\simeq\lambda(b_j^N)$ by based homotopies.

{\bfseries\color{ink} Ordered product of loops.} Put $g_j=\gamma_j(u_j)$ and $h_j(u)=b_j(u_j)\cdot(g_{j+1}\cdots g_b)$ using the action on loops. The homotopy on the first factor, acted on by the suffix, gives
\[
y g_1\cdots g_b \simeq (y g_2\cdots g_b)*h_1(u)^N .
\]
Apply the second homotopy to the orbit term and retain the appended loops. Continuing in this order gives
\[
am\simeq\lambda\bigl(h_b^N h_{b-1}^N\cdots h_1^N\bigr).
\]
Each power separately is in the image of $m^*:[G,W]_*\to[M,W]_*$ by \S{}3. Their ordered product lies there because precomposition is a group homomorphism. This step requires no commutativity. Choose $b':G\to W$ representing a preimage. Thus $am\simeq\lambda b'm$. Apply \href{https://webhomes.maths.ed.ac.uk/~v1ranick/papers/mayponto.pdf\#page=99}{May--Ponto, Theorem 6.1.1, (iii) implies (ii)} to a pointed CW approximation of the simple $R_S$-local space $A$. The theorem uses based homotopy classes by May--Ponto's Notations 0.0.3. Precomposition with $m$ gives a bijection on these classes into the approximation and hence into $A$. This works even if $c=1$ and $\pi_1A$ is nonzero. We obtain $a\simeq\lambda b'$ and $i=va\simeq v\lambda b'=*$ in the original $F$.

{\bfseries\color{ink} Application to Theorem A.} Take $S=\mathcal P$. If $r_j\le c$ then $v_*(\alpha_j/N)=0$ by connectivity. Otherwise it belongs to a divisible subgroup of a reduced group by \S{}2, so again vanishes. This proves sufficiency without first inferring nullity from the vanishing of the spherical maps.

A caution about arbitrary maps. For example, a top-cell collapse $\mathrm{SU}(3)\to S^8$ followed by a rational fundamental class $S^8\to K(\mathbb Q,8)$ is essential by orientation, is killed by all prime completions and vanishes on homotopy groups. Indeed the only rational degrees of $\mathrm{SU}(3)$ are 3 and 5, also seen from the $S^3$-bundle over $S^5$. This only illustrates the insufficiency of testing arbitrary maps. Even a cyclic extension exists, since one can add the value of this map to the second coordinate on $\mathrm{SU}(3)\times K(\mathbb Q,8)$.

\section{Realizing every tuple}

Choose the coordinates of the rational generator map in \S{}3 so that its degree $r+1$ part
\[
R_r:B\to K(\mathbb Q^{m_r},r+1),\qquad m_r=\operatorname{rank} L_r ,
\]
on looping takes a chosen basis of $L_r$ to the standard basis. An invertible rational change of coordinates suffices. Absorb the global sign of the boundary convention in this choice.

Given $u_r:L_r\to\operatorname{Div}(P_r)$, extend it to an additive homomorphism $h_r:\mathbb Q^{m_r}\to P_r$. For each basis image $x_1$ choose $x_{l+1}$ in the same divisible subgroup with $(l+1)x_{l+1}=x_l$ and send $a/l!$ to $a x_l$ on that coordinate. The formulas agree as the denominator increases, even for torsion images.

Take the product $R$ of the $R_r$ for $r\in D_c(G)$ and put
\[
\psi=\prod_{r\in D_c(G)}K(h_r,r+1)R_r,\qquad
E=\operatorname{hofib}(\psi),\qquad f:E\to B.
\]
The fiber of $f$ is the specified product of $K(P_r,r)$ and is $c$-connected. Looping $\psi$ realizes the tuple in the selected coordinates. All these homotopy fibers can be replaced by CW models. The projection $\operatorname{hofib}(R)\to B$ has fiber a product of $K(\mathbb Q^{m_r},r)$. These fibers are mod-$p$ acyclic for every prime, by rationality and the integral homology criterion for simply connected rational spaces. Thus the projection is a mod-$p$ equivalence by the Serre spectral sequence. It factors through $E$ over $B$, and its completed inverse followed by the map to $E_p^\wedge$ gives the required section.

This proves part 1. If any $\operatorname{Div}(P_r)$ is nonzero, pick a nonzero value on one free generator in that degree and zero elsewhere. The realized map is essential on $\pi_r$. This proves necessity in part 2 and completes the proof.

\section{Optimal bound with only the highest group prescribed}

Assume $\mathrm{Sec}(\mathcal P)$. For any compact connected Lie group with two largest distinct rational degrees $d>e\ge3$, the least connectivity guaranteeing nullity with only $\pi_dF=P$ prescribed and reduced is $e$. Theorem A gives sufficiency. At connectivity $e-1$, use one coordinate of $R_e$ from \S{}5 and the construction below. The same proof in the absence of a group restriction gives the sharp threshold $d$. For $G=\mathrm{SO}(q)$ with $q\ge5$, from the Pontryagin and Euler generators, see \href{https://www.math.uchicago.edu/~may/CHAR/charclasses.pdf\#page=57}{Bruner--Catanzaro--May, Chapter 7}, we get
\[
d=4\lfloor(q-1)/2\rfloor-1,\qquad
e=\begin{cases}5&q=6,\\d-4&q\ne6.\end{cases}
\]
In $\mathrm{SO}(8)$ there are two factors of degree seven. Both are included in \S{}4. The table compares the least uniform connectivity without group restrictions to the least one with the highest homotopy group prescribed and reduced. The last column also records the primes from Theorem B.

{\small\begin{center}\renewcommand{\arraystretch}{1.1}\begin{tabular}{@{}lrrl@{}}\toprule
$q$ & Unrestricted $d$ & Reduced top group $e$ & $S_k$\\
\midrule
5 & 7 & 3 & 2,3\\
6 & 7 & 5 & 2,3\\
7, 8 & 11 & 7 & 2,3,5\\
9, 10 & 15 & 11 & 2,3,5,7\\
11, 12 & 19 & 15 & 2,3,5,7\\
13, 14 & 23 & 19 & 2,3,5,7,11\\
15, 16 & 27 & 23 & 2,3,5,7,11,13\\

\bottomrule\end{tabular}\end{center}}
At $c=e$ only $d$ belongs to $D_c(G)$. The theorem gives a uniform guarantee exactly when the prescribed group $P=\pi_d F$ is reduced. A direct contraction of all lower sphere orbits in $A$ would require $e$-connectivity of $A$ on connectivity grounds alone. Here $A$ may be only $(e-1)$-connected. The class divided by $N$ on an $e$-sphere still lifts to loops because $\pi_eF=0$. This is precisely where \S{}4 saves a degree.

{\bfseries\color{ink} Failure at $e-1$.} For any prescribed $P$, including $P=0$, take $R_e:B\to K(\mathbb Q,e+1)$ detecting one degree-$e$ generator on looping. One can use the Euler generator for $q=6$ and the appropriate Pontryagin generator otherwise. Put
\[
E=\operatorname{hofib}(R_e)\times K(P,d)\to B
\]
by projection through the first factor. Its fiber is $K(\mathbb Q,e)\times K(P,d)$. Completed sections follow from the mod-$p$ equivalence on the first factor and the basepoint on the second. The orbit has nonzero $\pi_e$ component. The counterexample has connectivity two for $q=5$. Thus $e$ is sharp uniformly when only the top group is prescribed and reduced. Without a group restriction, repeat the construction with $R_d$ alone to obtain failure at $d-1$.

\section{A finite set of primes for detecting nullity}

Take $S=S(G)$ with the two hypotheses of Theorem B. The proof also works for any larger $S$ with both hypotheses imposed there. Suppose $i_*[\gamma_j]=0$ for the integral basis lifts in degrees above $c$. All lower degrees vanish automatically. For each sphere put $w=v_*(\alpha_j/N)$. Then
\[
Nw=i_*[\gamma_j]=0,\qquad w\in\operatorname{im}v_*.
\]
If $w\ne0$, some multiple of $w$ has order $p$ for a prime $p\mid N$, so $p\in S$. By \S{}2 this element has successive $p$-th roots inside $\operatorname{im}v_*$. The successive orders are $p,p^2,p^3,\ldots$, so the nested cyclic groups have union a Prüfer $p$-group. It is divisible by $p$ and multiplication by every other prime is invertible on it. This contradicts the torsion hypothesis. The compatibility of the roots matters, since membership in $\bigcap_{j\ge1}p^jP$ alone need not imply membership in $\operatorname{Div}(P)$. Thus $w=0$ and \S{}4 proves nullity. The converse is immediate.

\section{The exact exceptional primes for special orthogonal groups}

Throughout take $G=\mathrm{SO}(q)$, $q=2k+1$ or $2k+2$, $k\ge2$ and $1\le c<d=4k-1$.

{\bfseries\color{ink} Upper bound.} For every prime $\ell\notin S_k$, Serre's regularity theorem gives a space equivalence
\[
G_{(\ell)}\simeq\prod_j S^{r_j}_{(\ell)}.
\]
Apply the sufficiency in \href{https://www.sas.rochester.edu/mth/sites/doug-ravenel/otherpapers/Serre-Classes.pdf\#page=37}{Serre, Chapter V, \S{}5, Proposition 7} to the simply connected cover. Its dimension divided by its rank, minus one, is $2k$ for both $q=2k+1$ and $q=2k+2$. It is simple and classical, including $\mathrm{Spin}(5)\cong\mathrm{Sp}(2)$ and $\mathrm{Spin}(6)\cong\mathrm{SU}(4)$. The condition is $\ell\ge2k$. Since $2k$ is composite and $k\ge2$, such a prime satisfies $\ell>2k$ and is odd. The double cover becomes an equivalence at odd primes. See also the \href{https://arxiv.org/pdf/1405.0337\#page=1}{type table of Kishimoto--Tsutaya}.

By the local product lemma, $S(G)\subseteq S_k$. Apply \S{}7 with $S=S_k$. The examples below also imply $S(G)=S_k$, since any smaller set omits a necessary prime. Serre also gives the regularity range directly in his remark after Proposition 7. The two examples give separate necessity for the two detection hypotheses.

{\bfseries\color{ink} Why the torsion condition is needed at every listed prime.} Fix $p<2k$ prime, put $P=\mathbb Z[1/p]/\mathbb Z$ and take $b=p$ for $p$ odd, $b=4$ for $p=2$. Let $\psi:BG\to K(P,4k)$ represent the image of the integral $p_k$ under $1\mapsto 1/b\bmod\mathbb Z$. Set $f:\operatorname{hofib}(\psi)\to BG$ equal to the projection. Its fiber is $K(P,d)$. The coefficient map extends additively to $\mathbb Q\to P$ because $P$ is divisible. Thus $\psi$ factors up to homotopy through the rational $p_k$ and the comparison in \S{}5 supplies sections at every prime.

The only potentially nonzero homotopy homomorphism of $i=\Omega\psi$ is in degree $d$. If $\alpha:S^d\to G$ has adjoint $\overline\alpha:S^{4k}\to BG$, then the Hurewicz map $h$ and cohomology suspension $\sigma$ satisfy
\[
\langle \sigma p_k,h(\alpha)\rangle=\pm\langle p_k,h(\overline\alpha)\rangle.
\]
This follows by pulling loop evaluation back along the suspension of $\alpha$. Thus it suffices to evaluate $p_k$ on bundles over $S^{4k}$ and reduce via the coefficient map. Signs throughout depend on orientation and the boundary convention and do not affect vanishing. By complexification, $p_k=(-1)^k c_{2k}$ on the complexified bundle, and \href{https://webhomes.maths.ed.ac.uk/~v1ranick/papers/husemoller.pdf\#page=329}{Bott integrality, Husemoller, Chapter 20, Corollary 9.8} makes each value a multiple of $(2k-1)!$. This is divisible by $b$ except possibly for $k=2,p=2$.

In that case add a trivial line to any rank-five bundle, reducing to rank six. A rank-six oriented bundle on $S^8$ lifts through $\mathrm{SU}(4)\to\mathrm{SO}(6)$ by lifting its clutching map from $S^7$. The covering is obtained from the real form of $\Lambda^2\mathbb C^4$ fixed by the antilinear Hodge star for an invariant Hermitian metric and volume. Its differential is injective by simplicity and is an isomorphism by dimension, so this is a covering onto the connected group. Thus the complexified rank-six bundle is $\Lambda^2 V$ for an $\mathrm{SU}(4)$ bundle $V$. If $x_i$ are its four formal roots, the fourth power sum of the $x_i+x_j$, $i<j$, is $-4\sum_i x_i^4$ modulo products of positive-degree symmetric polynomials. To see the coefficient take half of the sum over all ordered pairs minus half the diagonal, giving $(8-16)/2=-4$. Lower Chern classes vanish on $S^8$, and Newton's identity gives $c_4(\Lambda^2 V)=-4c_4(V)$. This proves divisibility by four in the remaining case. Hence $i_*=0$ on every homotopy group.

Yet $i$ is essential. On $\mathrm{SO}(2k+1)$ there is an integral $d$-cycle $y$ with
\[
\langle \sigma p_k,y\rangle=\pm2.
\]
{\bfseries\color{ink} Integral normalization at two.} Compare \href{https://hirzebruch.mpim-bonn.mpg.de/id/eprint/160/1/22_Characteristic\%20classes\%20and\%20homogeneous\%20spaces\%20II.pdf\#page=64}{Borel--Hirzebruch, Appendix II, \S{}\S{}30.10--30.11, pp. 376--378}. In \S{}30.10 the unnumbered transgression theorem is followed by the direct-summand assertion, which cites \href{https://doi.org/10.2307/1969728}{Borel's 1953 paper, \S{}10}. Section 30.11 proves the preceding lemma. The following independent argument gives the integral pairing used here.

Write $G_k=\mathrm{SO}(2k+1)$ and let $\rho_k:G_k\to V_{2k+1,2}$ take the first two vectors. Let $\omega_k$ be an orientation generator of the two-frame manifold, and put $x_k=\rho_k^*\omega_k$. We first show, also for $k=1$, that
\[
\sigma p_k=\pm 2x_k\quad\text{in }H^{4k-1}(G_k;\mathbb Z).
\]
Over the unit sphere bundle of the universal oriented $(2k+1)$-plane bundle let $\zeta$ be the oriented orthogonal complement to the chosen vector. Write $(D,S)$ for its disk and sphere bundles, with $p:D\to BG_k$ the composite projection. Then $S$ is the associated two-frame bundle. Let $U$ be the integral Thom class of $\zeta$. The image of $U e(\zeta)$ under passage from relative to absolute cohomology is $e(\zeta)^2=p^*p_k$, by the Euler class formula and the splitting off of the chosen line. Pullbacks to $D$ are implicit.

Choose $P$ representing $p_k$ in the relative cochain complex of $(BG_k,\{b_0\})$, and a relative cocycle $Z$ representing $U e(\zeta)$. Choose $b$ with $db=p^*P-Z$. Over $b_0$ the pullback of $P$ is zero as a cochain, both on the disk bundle and later on the principal-bundle fiber. The fiber pair $(D_0,S_0)$ is the disk and sphere pair of $TS^{2k}$. The boundary isomorphism
\[
H^{4k-1}(S_0)\longrightarrow H^{4k}(D_0,S_0)
\]
takes $[b|_{S_0}]$ to $-[Z|_{D_0}]$, which evaluates to $\pm2$ on the relative fundamental class by the Thom isomorphism and the Euler number of $S^{2k}$. On $S$ we have $db=p^*P$. Pull $b|_S$ back along the frame projection $EG_k\to S$. Its differential is the pullback of $P$. Let $\pi:EG_k\to BG_k$ be the bundle projection. Its map of pairs to $(BG_k,\{b_0\})$ defines the relative pullback in
\[
\delta\,\sigma[P]=\pi^*[P]\in H^{4k}(EG_k,G_k;\mathbb Z),
\]
where $\delta$ is the boundary isomorphism. The restriction of our primitive to $G_k$ represents $\sigma[P]$, since its coboundary represents exactly that relative class. Lifting based paths from $e_0$ gives a map of pairs $(PBG_k,\Omega BG_k)\to(EG_k,G_k)$ over $BG_k$. The cone on $\Omega BG_k$ maps into $PBG_k$ by taking the initial segments of loops. Its projection to $BG_k$ gives loop evaluation on the quotient suspension. Naturality of the boundary then identifies this relative definition with cohomology suspension up to sign. The restriction is $\pm 2x_k$ integrally, including any torsion.

To prove indivisibility put $h_j\in H^{4j-1}(G_k;\mathbb Z)$ with $2h_j=\sigma p_j$ for $1\le j\le k$. Such classes exist by the coefficient sequence, since $p_j$ reduces to $w_{2j}^2$ by \href{https://www.math.uchicago.edu/~may/CHAR/charclasses.pdf\#page=75}{Bruner--Catanzaro--May, Theorem 9.3(i)} and suspension kills products of positive degrees. We claim the product of the $h_j$ evaluates to $\pm1$ on $G_k$ for every choice of halves. Differences between choices are killed by two, hence make no contribution to the torsion-free top degree. For $k=1$ the projection $\rho_1$ is a homeomorphism. In general $h_k=\pm x_k$ up to two-torsion, which does not affect a top evaluation. For $k>1$ let $\iota:G_{k-1}\to G_k$ include the oriented fiber of $\rho_k$ over the standard frame. Represent the orientation class by a relative generator supported on a small closed coordinate disk around that frame. Pullback to the product of the disk with $G_{k-1}$ and excision give
\[
\rho_k^*\omega_k\frown [G_k]=\pm\iota_*[G_{k-1}].
\]
By naturality the lower halves restrict to halves of the corresponding suspensions on $G_{k-1}$. Pairing their product with this formula and applying the induction hypothesis gives the claimed unit evaluation. Capping the fundamental class with the lower factors therefore gives $y$ with $\langle x_k,y\rangle=\pm1$.

For odd primes it suffices that the displayed pairing is a unit at that prime. For $p=2$ its value modulo four is essential. In even rank use the inclusion of the odd group and naturality. The class of $i$ evaluates on the image of $y$ as $\pm2/b$ modulo $\mathbb Z$, nonzero in $P$. For both examples only the integral pairing is used. The stronger cohomology identity above also records the torsion information in odd rank. This example has divisible torsion at $p$ alone and works for every $c<d$ in the stated range. Omitting $p$ defeats the implication in Theorem B. This proves minimality of the torsion exclusions.

{\bfseries\color{ink} Why the sections are needed.} Fix the same $p$ and $b$. Replace $P$ by the finite cyclic group $\mathbb Z/b$ and reduce $p_k$ modulo $b$. The spherical calculation is unchanged, and the evaluation on $y$ is now $\pm2\bmod b\ne0$. All fiber homotopy groups are reduced. For $\ell\ne p$ the fiber $K(\mathbb Z/b,d)$ has trivial reduced mod-$\ell$ homology, by unique division by $\ell$ and \href{https://webhomes.maths.ed.ac.uk/~v1ranick/papers/mayponto.pdf\#page=99}{May--Ponto, Theorem 6.1.1} with coefficients localized by inverting $\ell$. Thus $f$ is a mod-$\ell$ homology equivalence and has a section after $\ell$-completion. A section after $p$-completion is impossible. Indeed the nonzero class defining $\psi$ becomes zero on $E$, whereas a section would make pullback injective with coefficients $\mathbb Z/b$ by the mod-$p$ comparison and the coefficient exact sequences. This proves the claimed separate sharpness.

The same finite coefficient construction with $b=p$ for any prime $p\ge 2k$ again gives an essential orbit, with sections at every other prime. Vanishing on spheres is no longer asserted. Thus the uniform nullity implication of Theorem A cannot simply drop any one prime for these groups and $c<d$.

{\bfseries\color{ink} Proof of Corollary C.} The upper bound applies since $D_c(G)=\{d\}$. Conversely if $\operatorname{Div}(P)$ has an element $x$ of order $p$ for a prime $p<2k$, repeat the preceding construction directly with coefficients in $P$. For odd $p$ send $1$ to $x$. For $p=2$ choose $u$ inside the divisible subgroup with $2u=x$ and send $1$ to $u$. In both cases the coefficient map extends over $\mathbb Q$, its values on the spherical evaluations vanish, and evaluation on $y$ gives a nonzero element of $P$. The homotopy fiber now has precisely the prescribed type $K(P,d)$.

For instance the exceptional sets for $q=5,6$ and for $q=7,8$ are respectively $\{2,3\}$ and $\{2,3,5\}$. In the latter pair the prime five is necessary even when the only nonzero homotopy group of the fiber is the Prüfer $5$-group in degree eleven.

\section{Scope and comparisons}

The orbit is cyclic. The action extends the identity of $F$ and $i$ from the wedge to $F\times G$, so spherical restrictions lie in the Gottlieb groups. See \href{https://arxiv.org/pdf/math/0309423\#page=1}{Lupton--Smith, introduction} for the evaluation formulation and its history. The comparison over $B$ belongs to the setting of \href{https://math.uchicago.edu/~may/PAPERS/May\%20\%20fiberwise_localization.pdf}{May's fibrewise localization and completion}. Here $A$ is a homotopy fiber of a comparison with a fixed endpoint. Its map to $F$ has the direction needed to divide classes before mapping them to $F$. The contribution of \S{}\S{}2--4 is to combine this local lift with the uniform power on the suspension and the ordered loop correction.

\href{https://homepages.math.uic.edu/~hurder/papers/39manuscript.pdf}{Hurder's product theorem, Theorem 1.1 and \S{}2} uses multiplication of low-dimensional subgroups giving an actual homotopy equivalence. The \href{https://hexagonmath.org/2612.05225v1}{earlier connectivity theorem for frame orbits} supplies the comparison via completions and the rational product of spheres for special orthogonal groups. The present descent handles several degrees simultaneously. It replaces the need to contract each spherical orbit in a rational space by a correction using ordered products of loops, and it also works after inverting only the primes in $S(G)$. \href{https://arxiv.org/pdf/math/0509632\#page=4}{Félix--Lupton, Examples 1.2, Theorem 1.6 and Corollary 1.7} treat generalized evaluation maps after rationalization for a finite nilpotent target. Their discussion in \S{}4 distinguishes that result from rational nullity of general cyclic maps. The companion manuscript \emph{Detecting ordinary nullity of connecting maps out of special orthogonal groups} uses the same $p_k/4$ slice to test lifts from double suspensions. Here the prime set is uniform, and the finite cyclic examples detect the separate need for completed sections. \href{https://arxiv.org/pdf/math/0208194}{Maruyama} studies kernels on homotopy groups for self-maps of Lie groups, including regular primes.

{\bfseries\color{ink} Classical finite-generation case.} Under $\mathrm{Sec}(\mathcal P)$, nullity for a simply connected fiber with all homotopy groups finitely generated already follows from \href{https://webhomes.maths.ed.ac.uk/~v1ranick/papers/mayponto.pdf\#page=196}{May--Ponto, Theorem 13.1.1 and Corollary 13.1.2}. Indeed completion at a prime preserves the fiber square for $F\to E\to B$ by \href{https://nyjm.albany.edu/j/2024/30-20v.pdf\#page=1}{Ronan, Theorem 1.1}. The composite $G\to F\to F_p^\wedge$ agrees up to homotopy with the map through $\Omega(B_p^\wedge)$ and the completed boundary, which is null because of the section. In the cited corollary the source must be a finite nilpotent CW complex and the target nilpotent with finitely generated homotopy groups. Under those hypotheses the map from homotopy classes into the product of the sets of homotopy classes between the respective prime completions is injective. For each prime the composite above is null, so the completed map is null by the universal property of completion. Apply injectivity with source $G$ and target $F$. If only the groups through $\dim G$ are finitely generated, use Theorem A directly. Every degree in $D_c(G)$ is at most $\dim G$, by the rational product of spheres in \S{}3, and every finitely generated abelian group is reduced. In fact Theorem A only needs reducedness in those selected degrees. Theorem B addresses detection with sections at a specified set of primes. The hypotheses do not by themselves establish a new smooth Haefliger case.

\end{document}